\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}

\newcommand{\R}{\mathbb R}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Local stability of the trigonometric moment arc]{Local stability of the trigonometric\\ moment arc for convex hull volume}
\begin{abstract}
We prove a quadratic stability inequality for the signed
determinant integral of unit tangent fields. For Lipschitz
fields close to the extremal trigonometric field in the
Lipschitz norm, the same conclusion holds for the absolute
integral. Thus the classical maximizing convex arc is a
strict local maximum among unit-speed curves, up to isometry,
without imposing convexity. In bounding the sign error we
integrate the nearest parameter first. This removes the
singularity from a product of small circular distances.
\end{abstract}
\maketitle

\section{Results}
Fix $d\ge3$ and write $m=\lfloor d/2\rfloor$. Set
\[
 \omega_j=\begin{cases}
 (2j-1)\pi&d=2m,\\
 2j\pi&d=2m+1,
 \end{cases}\qquad
 B=d^{-d/2}\prod_{j=1}^m(2/\omega_j).
\]
Let $w:[0,1]\to\R^d$ have successive pairs
$\sqrt{2/d}(\cos\omega_j t,\sin\omega_j t)$ and in odd
dimension one additional coordinate $1/\sqrt d$.
Choose orientation so its increasing determinants are
positive. For a measurable unit field $u$ write
\[
 D_u(t)=\det(u(t_1),\ldots,u(t_d)),\quad
 J(u)=\int_\Delta D_u,\qquad I(u)=\int_\Delta |D_u|,
\]
where $\Delta$ is the ordered open simplex of times in
$(0,1)$. Put
\[
 E(u)=\min_{Q\in O(d)}\int_0^1 |u(t)-Qw(t)|^2\,dt,\qquad
 g=1-(\omega_m/\omega_{m+1})^2 .
\]
Use the same frequency progression at $m+1$.

\begin{theorem}\label{main}
For every measurable unit field,
\[
                     |J(u)|+BgE(u)/28\le B .
\]
There is $\epsilon_d>0$ such that if $u$ is within
$\epsilon_d$ of some $Qw$ in supremum norm plus Lipschitz
seminorm, then
\[
                   I(u)+BgE(u)/56\le B .
\]
\end{theorem}

In particular the primitive of $w$ maximizes hull volume
locally modulo isometries in the unit-speed $C^{1,1}$ class.
Indeed for any curve with unit tangent $u$ the absolute
determinant bound gives $d!$ times hull volume at most
$I(u)$ \cite{T,O}. For $w$ equality holds by the convex
arc formula \cite{N,O}. This addresses a neighborhood in
the fixed length problem of \cite[II.4]{K}. The spatial
calculation of \cite{L} gives a numerical neighborhood.
Neither gives a global comparison for $I$.

\section{A global gap for the signed integral}
We quantify the signed integral argument of \cite{O}.
The $d$ coordinate rows of $u$ in real $L^2[0,1]$ have
Gram eigenvalues $\lambda_i$ summing to one. Orthogonally
mix the rows to diagonalize the Gram matrix. If any eigenvalue
vanishes then $J=0$ and $E\le4$ suffices. Otherwise write
the new rows as $\sqrt{\lambda_i}f_i$ with $f_i$ orthonormal,
spanning a space $F$. Let $F_*$ be the span of the rows
of $w$ and let $p$ be the squared determinant of projection
from $F$ to $F_*$. Write
\[
 a=d^{d/2}\prod_i\sqrt{\lambda_i},\qquad
 q=\frac{|J(f)|}{\prod_{j=1}^m(2/\omega_j)} .
\]
Thus $|J(u)|=Baq$, and $a\le1$ by arithmetic-geometric mean.
We will show $q\le1$ and
\begin{equation}\label{spectral}
                        g(1-p)\le6(1-q).
\end{equation}

Let $K$ have kernel $\operatorname{sgn}(t-s)$, mapping a
function of $t$ to one of $s$. In even dimension $J(f)$
is the Pfaffian of $(\langle f_i,Kf_j\rangle)$. In odd
dimension border this matrix by a first row of means and
the opposite column, with zero corner. Indeed expansion
into matchings gives an integral over the cube of the product
of the coordinate functions times the Pfaffian of the sign
matrix, bordered by ones if necessary. This last Pfaffian
is one for increasing times by expansion along the first
row. Permuting times gives the determinant signs.

In even dimension the singular values of $K$ occur in
pairs $2/\omega_j$, with cosine and sine singular planes
at the indicated frequencies. In odd dimension the same
description with the odd-dimensional frequencies applies
to $K$ compressed to mean-zero functions. This follows
by direct integration and completeness of the Fourier basis,
multiplying by $e^{\mathrm i\pi t}$ in the even case.

First take an orthonormal frame of $2m$ rows for the
applicable operator and let $q_0$ be the absolute Pfaffian
of its compression divided by $\prod_{j\le m}(2/\omega_j)$.
Let $p_0$ be the squared projection determinant to the
leading $m$ planes. Then
\[
                q_0^4\le p_0+(1-g)(1-p_0).
\]
Indeed the fourth power before normalization is the squared
determinant of the compression. Dropping the output projection
can only increase squared volume. By Cauchy--Binet the latter
is a sum of squared singular value products with weights
the squared coordinate minors of the frame in the singular
basis. These sum to one, by finite truncation and passage
to the limit. The leading weight is $p_0$, and any other
product loses a factor at least as large as the indicated
gap. Hence $g(1-p_0)\le4(1-q_0)$.

For even $d$ this suffices. For odd $d$ rotate the frame
in $F$ to put all means on the first row, with mean
$b=\|\operatorname{proj}_F 1\|$. The remaining rows give
$q_0,p_0$ as above. Border expansion gives $q=bq_0$, and
expansion at the constant column gives $p=b^2p_0$. Thus
$g(1-p)\le2(1-b)+4(1-q_0)\le6(1-q)$ in this case also.

The squared distance to the rows $f_i/\sqrt d$ is
\[
  2-\frac2{\sqrt d}\sum_i\sqrt{\lambda_i}\le2(1-a)
\]
by arithmetic-geometric mean and $a^{1/d}\ge a$. The
singular values of projection between the two row planes
are at most one and have squared product $p$, so each is
at least $p$. Aligning orthonormal frames by the singular
value decomposition gives mean squared row distance at most
$2(1-p)$, which is the corresponding bound for the rows
scaled by $1/\sqrt d$. Thus
\[
 E\le4(1-a)+4(1-p),\qquad gE\le28(1-aq)
\]
by \eqref{spectral}. This proves the first assertion.

\section{The sign error}
Rotate $u$ so that the minimizing comparison in $E$ is
$w$ itself. In this alignment
\[
 e=u-w,\qquad \eta=\|e\|_\infty,\qquad
 \epsilon=\eta+\operatorname{Lip}(e)
\]
give $\epsilon\to0$ whenever the distance to the orbit in
the hypothesis tends to zero. Indeed the nearest $L^2$
comparison and any uniformly good comparison approach
one another in $L^2$, hence also in Lipschitz norm on
the finite-dimensional space of matrix multiples of $w$.
We may assume $0<\epsilon<1$. In particular
\begin{equation}\label{peak}
                          \eta^3\le8\epsilon E
\end{equation}
since from a maximum point one side of length
$\eta/(2\epsilon)$ has $|e|\ge\eta/2$.

Write $D=\binom d2$, $r_{ij}=\min(|t_i-t_j|,1-|t_i-t_j|)$
and $V(S)=\prod_{i<j\text{ in }S}r_{ij}$. Constants in
$\lesssim$ depend only on dimension. For the full label
set $U$, we have on $\Delta$
\begin{equation}\label{vand}
  D_w\asymp V(U),\qquad
  \left\|\bigwedge_{i\in S}w(t_i)\right\|\lesssim V(S).
\end{equation}
Indeed change coordinates to complex exponentials and
remove a common unit phase from each column. The resulting
rows are consecutive powers from zero through $d-1$ of
$z_i=e^{2\pi\mathrm i t_i}$. The full determinant is a
Vandermonde, and each smaller minor is divisible as a
polynomial by the corresponding Vandermonde. The remaining
factors are bounded on the unit torus. Chord and circular
distances are comparable, and the full real sign is
constant on the ordered simplex.

We claim
\begin{equation}\label{target}
              \int_\Delta(-D_u)_+\lesssim
                        \epsilon^{1/(D+1)} E
\end{equation}
for sufficiently small $\epsilon$. Put $\delta=\epsilon^{1/(D+1)}$.
On $D_u<0$ some pair has circular distance below $\delta$,
since the determinant changes by $O(\epsilon)$ whereas
a separated tuple has $D_w\gtrsim\delta^D$.

Expand $D_u-D_w$ in changed columns. On the negative set
choose a term of largest magnitude. It dominates both
$D_w$ and $-D_u$ up to a dimension factor. If at least
two columns changed in this term its absolute value is
bounded by a constant times $\sum_i |e(t_i)|^2$. Even with
one time fixed, the other times giving some pair below
$\delta$ have measure $O(\delta)$ by a union bound.
This case contributes $O(\delta E)$.

Otherwise let $i$ be the single changed column and
$f=|e(t_i)|$. From \eqref{vand} we get
\[
      -D_u\lesssim fV(U\setminus\{i\}),\qquad
      \prod_{k\ne i}r_{ik}\lesssim f .
\]
Take a nearest neighbor $j$ to $i$ and freeze every
variable except $t_j$. With $P=\prod_{k\ne i,j}r_{ik}$
the allowed length for $t_j$ is $O(f/P)$ since
$r_{ij}P\lesssim f$. On the other hand
$r_{jk}\le2r_{ik}$ for every remaining $k$, so
$V(U\setminus\{i\})\lesssim P$. Thus integration in $t_j$
costs at most $O(f^2)$ uniformly, even for very small $P$.
All coincidences can be discarded as null sets.

If any two frozen times are within $\delta$, this gives
$O(\delta E)$ as before. Otherwise $P\ge\delta^{d-2}$
and $r_{ij}\lesssim\eta/\delta^{d-2}<\delta/2$ for
sufficiently small $\epsilon$. Every other pair is now
at least $\delta/2$ apart. If $|t_i-t_j|=r_{ij}$, subtract
column $i$ from column $j$ in both determinants. The
difference column for $w$ has norm $O(r_{ij})$ and changes
by at most $\epsilon r_{ij}$, so
\[
    |D_u-D_w|\lesssim\epsilon r_{ij},\qquad
    D_w\gtrsim r_{ij}\delta^{D-1}.
\]
This precludes a negative sign. In the remaining case the
pair crosses the ends, so $t_i$ lies within
$O(\eta/\delta^{d-2})$ of an endpoint. Integrating the
$O(f^2)$ bound there gives
\[
      O(\eta^3/\delta^{d-2})=O(\delta E)
\]
by \eqref{peak} and $D+1\ge d-1$. Summing over the finitely
many choices proves \eqref{target}.

Finally $I(u)=J(u)+2\int_\Delta(-D_u)_+$. For sufficiently
small $\epsilon$ the second term is at most $BgE/56$.
The signed bound proves Theorem~\ref{main}.

\section{Scope}
As in \cite{L}, the bound on $I$ also applies to a compact
connected set of length one whose unoriented tangent law
admits the indicated parametrization $u$. Its hull volume
times $d!$ is bounded by $I(u)$ by the connected-set
determinant inequality of \cite{O}. At equality with $B$
the law is the trigonometric one, and the equality result
of \cite{O} applies by \eqref{vand}. The result requires a restriction
on the law. Hausdorff neighborhoods remain untreated.

The module \texttt{Item20MomentStability.lean} checks the
scalar compression gap, combination of factors, nearest
neighbor product bound, cancellation and final comparison.
The Hilbert space and integration arguments and the geometry
are outside Lean.

\end{document}